\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{thm}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\norm}[1]{\lVert #1\rVert}
\begin{document}
\noindent QSPACE-DUALITY-P4 \hfill v1, 1 January 2027
\par\medskip\hrule\bigskip
{\LARGE\bfseries Stability radii with prescribed slopes\\[3pt]
Feasibility and arithmetic degree\par}
\medskip
\noindent Atsuo Sadahiro
\paragraph{Abstract.}
For a prescribed two-point schedule, how large can the algebraic degree of its uniform intercept tolerance be when all labels and slopes are fixed in advance? We first decide strict feasibility. For unequal outer slopes one tangent per sign of the interpolated slope suffices, and one rotating block suffices whenever rotation is necessary. We then reduce the sharp degree to real tests for the location of a global minimum. With $d$ rotating profiles and square-class rank $\rho$, a regular cell can contribute $2^{d+\rho}(3d+2)$, while a repeated denominator root reduces this bound to $2^{d+\rho}(3d+1)$. In one family this loss is unavoidable. In another, the same slopes admit both degrees. We also treat equal outer slopes and zero slope corrections. With fixed directions the tests reduce to one variable, and the maximum gap and capped degrees can differ.

\section*{Introduction and relation to earlier work}
A prescribed mixture of two selected rows must remain uniquely optimal at every interior mean. Every other row can enter that mixture at a cost in objective value. The smallest normalized cost determines how much simultaneous intercept error the schedule can tolerate before support is lost. One may also require the perturbed numerator to stay positive. We study the arithmetic of both thresholds for rational data.

Slopes can be held fixed at two stages. The first is during perturbation of one instance. The second is during maximization of the degree over a family of instances. We impose both restrictions. For example, Section 17 fixes the outer slopes at $-1/20,-1/100$ and specifies the intermediate slope by a discrepancy $\delta$. With one rotating block the maximum gap degree is ten for $3\le\delta\le5$ except at $\delta=4$, where it is eight. In contrast, Section 15 exhibits a single slope list for which the same two degrees occur at different minima as the other data vary. A count on one sign interval alone cannot decide the maximum.

\paragraph{What is inherited.}
The affine-slope analysis [4, Sections 4, 6--7] gives the uniform radius reduction in that setting and the capped maximum $2^n\max(1,3d-2)$ when the number of blocks and profile count are prescribed. It already uses signs of radicals, recovery of a field from derivatives of the value and rational specialization. The unrestricted-slope analysis [1, Sections 1--5] gives the one-edge gap maximum $2^{d+\rho}(3d+2)$ and separates it from the cap. The path result [2, Sections 2--3] treats compatibility across shared rows with prescribed labels. In [1,2] slopes may be chosen in the attainment constructions. Here there is one edge and no shared-knot compatibility problem. Section 12 refines the zero-correction result by prescribing the grouping and rank and separating the two thresholds.

\paragraph{Reading the results.}
For equal outer slopes use Theorems 1 and 6. For unequal outer slopes start with Theorem 3 for feasibility and Theorem 8 for the degree. Theorems 4, 6 and 7 supply its arithmetic ingredients. The real tests in Theorem 8 allow ties and use only one planar representative per rotating group. The proof explains how to recover the prescribed type and keep a minimizing point on the desired interval. Theorem 10 gives an explicit elimination for fixed directions.
\newpage
\section*{Related questions in optimization}
\paragraph{Simultaneous perturbations.}
Wendell [5] studies tolerances for independent simultaneous coefficient changes in linear programming. Berthold, Heller and Seidel [6] put several robustness radii in a common inverse optimization framework. Our uncertainty set is a box in the intercepts. The schedule is required to work over a continuum of means and weight parameters. The quantity maximized across admissible rational inputs is the field degree of a radius, rather than the radius measured in units of payoff.

\paragraph{Three different degree questions.}
Nie and Ranestad [7] analyze algebraic degrees of optimizer coordinates under genericity assumptions. Lindberg, Monin and Rose [8] count critical points for structured sparse polynomial optimization. Rostalski and Sturmfels [9, Eq.~(3.2)] give a polynomial relation for the optimal value function in a duality setting. These comparisons distinguish the count of critical points, the degree of a coordinate and the field degree of an attained value. In Section 13 a stationary coordinate of degree eight gives a radius of degree sixteen in one instance and eight in another. In the present problem one must also select the positive square roots, enforce inequalities on a closed interval and rule out competing rows and endpoints. The cap can change the answer even when the gap minimum is unique.

\paragraph{Eliminating Euclidean norms.}
Bajaj [10] studies algebraic solvability of geometric optima, including the line-restricted Weber problem. Nie, Parrilo and Sturmfels [11] eliminate radicals to study the defining equation of a sum-of-distances level set. Ottaviani and Sodomaco [12] study a polynomial encoding distances to an algebraic variety. The present gap involves projections onto normalized affine vectors as well as lengths. In particular, even when the slope correction vanishes, differentiating a projection introduces a cubed length in the denominator. Section 12 tracks a simultaneous sign symmetry, and Section 14 removes a common factor before counting stationary solutions. A repeated root there belongs to the homogenized cell denominator, not necessarily to the stationary equation.

\paragraph{Tools and limits.}
We use the degree of the pole divisor of a nonconstant rational function on a smooth projective curve [13]. For the specialization step, [3, Proposition 3.3.5] places failures of irreducibility in a thin set. By [3, Theorem 3.5.3] one can choose finitely many finite places, excluding the real place, and local open conditions avoiding that set. Weak approximation in affine parameter space simultaneously meets those conditions and the prescribed real open box. These steps apply after the independent parameters have been identified. The final decidability step uses real quantifier elimination [14, Section 2]. The extra work here is to show that the specific real conditions are necessary and sufficient for sharp arithmetic degrees. We do not infer priority from this comparison.

\newpage
\section{A fixed slope question}
Normalize the rational labels of the selected rows to $0,1$. There is a nonempty finite set of other rows at distinct rational $\theta_j\in(0,1)$. In Sections 1--5 fix both outer slopes at $s$ and the intermediate slopes at $s_j$, all rational. Write
\[
 k_j=\frac{(s-s_j)s}{1+s^2}.
\]
For a probability vector $p$ at prescribed mean label, maximize
\[
 \frac{T(p)}{\sqrt{1+(\sum_i s_i p_i)^2}},\qquad
 T(p)=\beta^\top p-\sum_{\ell=1}^n w_\ell(q)\norm{\sum_i p_i v_{i\ell}} .
\]
Here $n\ge1$, intercepts and Euclidean vectors are rational, and the weights are nonnegative affine functions on $[0,1]$ with rational coefficients. Require $\tau=\min_{i,\ q\in\{0,1\}}T(e_i)>0$, with $i$ ranging over all rows and $q$ over its endpoints. The prescribed solution at mean $t$ mixes only the outer rows, with probabilities $1-t,t$. Write $V_\ell(t)$ and $\beta(t)$ for their interpolants, $T(t)$ for the corresponding numerator, and require $V_\ell(t)\ne0$ throughout the closed interval.

Put $W_{j\ell}=V_\ell(\theta_j)-v_{j\ell}$. The radius reduction of [1,2,4] uses
\begin{align*}
 G_j(t)&=\beta(\theta_j)-\beta_j-\sum_\ell w_\ell(q)
 \frac{\langle V_\ell(t),W_{j\ell}\rangle}{\norm{V_\ell(t)}}-k_jT(t),\\
 D_j(t)&=1+|1-\theta_j-k_j(1-t)|+|\theta_j-k_jt|.
\end{align*}
Assume strict support $G_j>0$ for every $t,j$ and weight endpoint. The gap radius is $R_g=\min G_j/D_j$ over those tests. The radius of the open box $\|\Delta\beta\|_\infty<r$, capped at positivity, is $R=\min(R_g,\tau)$. Slopes stay fixed during perturbation.
\paragraph{Why the gap gives the radius.}
The argument applies also to Section 6 with $S(t)$ the interpolated slope, $k_j(t)=(S(\theta_j)-s_j)S(t)/(1+S(t)^2)$ and arbitrary outer slopes. Fix a weight parameter and an interior mean $t$. Write $p_t=(1-t)e_0+te_1$ for the prescribed mix and let $\gamma$ be its objective value. For positive residuals $\gamma>0$. Subtract $\gamma$ times the denominator from the numerator. The resulting function is concave and vanishes at $p_t$. Every feasible displacement from $p_t$ is a nonnegative combination of
\[
 e_j-(1-\theta_j)e_0-\theta_j e_1 .
\]
Indeed the coefficients are the entrant masses, since the two outer changes are determined by mass and mean. In this direction the derivative of the transformed objective is $-G_j(t)$, by differentiating the nonvanishing mixed norms. A nonzero displacement therefore gives a strict decrease if all gaps are positive. A negative gap permits improvement along a sufficiently short feasible step.

Writing the two coefficients in the absolute values of $D_j$ as $a_j,b_j$, an intercept perturbation changes $G_j$ by
$a_j\Delta\beta_0+b_j\Delta\beta_1-\Delta\beta_j$.
The largest possible decrease on a closed box of radius $r$ is $rD_j$. If $0<r\le\min(R_g,\tau)$, strict inequality in the open box preserves both support and positivity, including at the threshold radius. If $R_g<\tau$, any larger radius allows a perturbation of size strictly between $R_g$ and the smaller of that radius and $\tau$ which makes a gap negative. Even if the defining test is at an endpoint, continuity gives a negative gap at a nearby interior mean. At the endpoint itself only the outer point is feasible. If the cap is smaller or tied, a larger box violates positivity. Affinity in the weight parameter reduces both gap and residual tests to its endpoints. Thus $R$ is the uniform open-box radius under the positivity requirement. We call $R_g$ the gap threshold even when it exceeds $\tau$.

\newpage
\section{Feasibility and degree}
Call a block fixed-direction if its two outer vectors are collinear. Nonvanishing then makes them positive multiples of one another. Otherwise call it rotating. Its squared length is a quadratic with negative discriminant by strict Cauchy--Schwarz. Distinct nonproportional such quadratics cannot share a complex root, since real coefficients force the conjugate root as well.

Prescribe a labelled set of fixed-direction blocks and a partition of the others into $d$ groups. The squared lengths within a group are proportional as polynomials, with different groups nonproportional. Using one representative per group, record the squared-length ratios to that representative and the squared left lengths of fixed blocks. Prescribe their rank $\rho$ modulo rational squares, $0\le\rho\le n-d$. The individual scale values are free. Changing the representative divides the ratios by one of them, leaving their span unchanged. The scale roots generate a field $L$ of degree $2^\rho$ by the square-class argument of [1, Section 5]. Indeed, successive independent roots double the degree: in the preceding multiquadratic field any nonzero element with rational square is a simultaneous sign eigenvector and hence a rational multiple of a squarefree monomial.
\begin{thm}
Positive strict data exist exactly when $k_j<1$ for every $j$. Suppose this holds and some $k_j\ne0$. With all labels and slopes fixed, write
\[
 m=2^{d+\rho}\max\{1,3d\}.
\]
Then the sharp maxima over the remaining data are
\[
 \max[\Q(R_g):\Q]=m,\qquad
 \max[\Q(R):\Q]=\max(m,2^n).
\]
Unit weights and rational planar vectors suffice. The maxima may use different data.
\end{thm}
\paragraph{Feasibility.}
At $t=\theta_j$ Cauchy--Schwarz gives
\[
 G_j(\theta_j)\le (1-k_j)T(\theta_j)-T(e_j).
\]
Both numerators are positive by concavity and the row assumption. Conversely fix any admissible vectors (constructed below) and unit weights. Assign each intermediate row a fixed intercept exceeding its cost and give the outer rows a common $B$. Uniformly $G_j=(1-k_j)B+O(1)$, proving sufficiency.

\paragraph{Upper bound.}
Work on a sign interval for the affine terms of $D_j$. At a genuine corner its derivative jumps upward and $(G_j/D_j)'$ jumps downward by strict support, so no such corner minimizes. A constant minimizing cell thus reaches an original endpoint. Suppress $j$. Over the field $L$ of recorded square roots, $[L:\Q]=2^\rho$, write
\[
 f=\frac{N+\sum_{i=1}^d M_i/y_i}{D},\qquad y_i^2=Q_i(t),
\]
where $Q_i$ are representative squared lengths. Fixed directions give affine lengths and constant projections, so $\deg N,\deg D\le1$, $\deg M_i\le2$. With $J(P)=P'D-PD'$,
\[
 D^2 f'=J(N)+\sum_i\frac{Q_iJ(M_i)-Q_i'M_iD/2}{y_i^3}.
\]
The first term is constant. The degree-four terms in each numerator cancel, leaving degree at most three.
\newpage
Multiply by $\prod_i y_i^3$ and take the product over signs. Its degree is at most $2^d3d$. Each representative has disjoint simple zeros from the others, so this norm is nonzero on a nonconstant cell. At a real stationary point all radicands are nonzero, also at every conjugate over $L$. Distinct conjugate tuples over a common coordinate give distinct vanishing sign factors locally, counted with multiplicity. Thus the tuple degree over $L$ is at most the product degree, as in [1]. Endpoints cost at most $2^d$ over $L$. For $d=0$ the ratio is fractional linear per cell and endpoints suffice. Each row residual has degree at most $2^n$.

\section{Attaining the bound}
Choose a row with $k=k_j\ne0$, label $\theta$. Set $u=t-\theta$ and $\beta(t)=B+Cu$. Write $A=(1-k)B-\beta_j$. Near zero both absolute-value arguments are positive, as they equal $(1-k)(1-\theta),(1-k)\theta$ at zero. Thus $D=2-k$ there.

\paragraph{Preserving the prescribed type.}
Assume $d>0$. Give one representative in each group $V_i=(r_i,u)$ with distinct positive integral $r_i$. Include one scale slot per extra group member and per fixed block. Use $\rho$ independent squared norms among the slots and $1$ elsewhere. For instance take $1+l^2$ with each positive integer $l$ divisible by all preceding radicands. These pairwise coprime nonsquares are norms of Gaussian integers. For an extra member multiply the representative as a complex vector by the corresponding Gaussian integer. For a fixed block use that integer as a constant vector. Put $Y(u)=\sum_\ell\norm{V_\ell(u)}$. All slopes and labels remain unchanged.

\paragraph{An interior minimum.}
With $C=0$, set the first representative discrepancy to $(a,0)$ and all others to zero at row $j$. Set $A=a-kY(0)+\epsilon$. Then
\[
 G_j(u)=\epsilon+a\left(1-\frac{r_1}{\sqrt{r_1^2+u^2}}\right)
                  + k(Y(u)-Y(0)).
\]
Dividing the parenthesis by $u^2$ gives a continuous strictly positive function after extension at zero. The other difference divided by $u^2$ is bounded, since $Y$ is smooth and even. Choose $a$ large enough that $G_j\ge\epsilon+c u^2$ for some $c>0$, including when $k<0$. For sufficiently small $\epsilon>0$ the minimum of $G_j/D$ is unique at zero: the denominator is constant nearby and bounded on the compact complement. The minimum is nondegenerate.
\newpage
Choose fixed positive residuals above one for the other entrants. Increase $B$ to make all other ratios and the cap exceed one, since $\beta_j=(1-k)B-A$ also grows. Choose $\epsilon<2-k$. These conditions give a real open box in $A,C$ and all the chosen row's discrepancy coordinates $W_\ell$. Indeed near zero the second derivative stays positive, and away from that neighborhood there is a strict gap. The minimizing point may move but remains in the constant-denominator interval. The center of the box need not be rational.

\paragraph{Stationary map.}
Use $K=L(A,(W_\ell)_\ell)$ with independent parameters. On the smooth projective curve with field $\mathcal T=K(u,y_1,\ldots,y_d)$ the local formula is
\[
 f=\frac{A-kCu+kY-\sum_\ell\langle V_\ell,W_\ell\rangle/\norm{V_\ell}}{2-k}.
\]
The square roots denote algebraic functions on this curve with the positive real branch used in the box. Solve $f'=0$ for $C=C_*$. The coefficient $-k$ in the numerator derivative is a nonzero constant. At each zero of $Q_i$ the derivative of $r_i/y_i$ has a pole of order three, with an independent discrepancy coefficient. No cancellation is possible. At infinity each $y_i$ grows linearly and the derivatives are bounded. There are no other poles. The $2d$ branch values each have $2^{d-1}$ geometric points above them. Counting the pole divisor yields
\[
 [\mathcal T:K(C_*)]=3(2d)2^{d-1}=3d\,2^d .
\]
\paragraph{Recovering the value.}
Let $F=\Q(A,C_*,(W_\ell)_\ell)$ and $v=f|_{C=C_*}$. The parameters are independent over $L$ since $C_*$ is nonconstant. Parameter derivatives of $v$ belong to $F(v)$ by separability and implicit differentiation. Motion in $u$ cancels by stationarity. Hence
\[
 \partial_Cv=-ku/(2-k),\qquad
 \nabla_{W_\ell}v=-V_\ell/((2-k)\norm{V_\ell}).
\]
Recover $u$, then every length by a nonzero component, hence $L$ and all $y_i$. Thus $F(v)=\mathcal T$ and the degree is $m$. Apply Hilbert irreducibility with real approximation [3] as in [2, Section 3], excluding coefficient poles and the discriminant. The minimal polynomial identity holds at every minimizing stationary point in the box: substitute $C_*$ and clear denominators, which apart from constants and excluded coefficient poles use only nonvanishing representative roots. All squarefree coefficients vanish identically. A rational specialization therefore gives $R_g=R$ of degree $m$.
\newpage
\paragraph{Endpoint and cap constructions.}
If $d=0$, use only constant blocks with the same scale choice. Take $C=0$ and all discrepancies at the chosen row zero. Now $G_j=A+kY$ is constant. Choose rational $A$ giving a small positive gap, then increase $B$ as above. The maximum of the convex $D$ is rational at an endpoint. Every nonidentity sign automorphism changes $Y$ because it negates at least one positive length. Thus the minimum has degree $2^\rho$, including rank zero.

To attain cap degree $2^n$ choose separate vectors at one intermediate row with $n$ independent squared classes. Give that row a rational intercept with residual in $(0,1)$ and the other intermediate rows residuals above one. Increasing the common outer intercept makes every gap ratio exceed one. The same sign argument proves the claim.

\section{Examples with two corners}
Use labels $0,1/2,1$, slopes $(1,-1/2,1)$ and $u=t-1/2$. Thus $k=3/4$ and
\[
 D=\max(5/4,1+3|u|/2).
\]
Take $\beta(t)=40+2u/15$. For each $r$ in a list $I$ take outer mixture $(r,u)$ and entrant vector $(-1,0)$. In the last case add a constant block $(1,1)/100$ at every row. The entrant intercept is $10-A$.
\begin{center}
\begin{tabular}{ccccc}
\hline
$I$ & $A$ & $(d,\rho)$ & Degree & Radius (approx.)\\\hline
$1$ & $7/5$ & $(1,0)$ & 6 & 0.118544271702257\\
$1,2$ & $29/10$ & $(2,0)$ & 24 & 0.118967413197698\\
$1,2$ & $29/10$ & $(2,1)$ & 48 & 0.127452694571937\\\hline
\end{tabular}
\end{center}
With $q_r=r^2+u^2$, $m_r=r(r+1)$, the gap is
\[
 G=A-u/10+\sum_{r\in I}(k\sqrt{q_r}-m_r/\sqrt{q_r})+\eta,
\]
where $\eta=3\sqrt2/400$ only in the last case and zero otherwise. Each summand has second derivative $kr^2/q_r^{3/2}+m_r(r^2-2u^2)/q_r^{5/2}>0$. Thus $G\ge G(0)-u/10>0$ and the cap exceeds one. At $b=1/6$ direct bounds give $G(b)>G(0)$ and $G'(b)>(3/2)G(0)/(5/4)$. Convexity excludes the entire right tail, and $G(-u)>G(u)$ for $u>0$. Since $G'(0)<0$, the unique minimum is in $(0,b)$. The script \texttt{real.py} checks the inequalities and brackets the values by rational arithmetic.
\newpage
\section{Certificates for the examples}
Put $K_r=u(kq_r+m_r)$, $X_r=K_r/q_r^{3/2}$ and $L=-1/10$. The interior equation is $L+\sum X_r=0$. For one group, eliminate $u$ between
\[
 100K_1^2=q_1^3,\qquad
 10K_1(5z/4-A+u/10)=(kq_1-m_1)q_1 .
\]
The resultant is irreducible of degree six up to a scalar.

For two groups write $c=q_1^3$, $d'=q_2^3$. The primitive integer polynomial obtained from
\[
 (L^2cd'+K_1^2d'-K_2^2c)^2-4L^2 K_1^2 c(d')^2
\]
is irreducible of degree 24 by exact factorization. Call it $P$. In $\Q[u]/(P)$ recover $X_1=(X_2^2-X_1^2-L^2)/(2L)$ from the rational squares and $X_2=-L-X_1$. Then $1/\sqrt{q_r}=q_r X_r/K_r$. The radius without the fixed block, denoted $v$, belongs to this field.

Adding the fixed block shifts the interior ratio by $3\sqrt2/500$. To justify doubling the field first, $P$ has a simple root at 11 modulo 29. Hensel lifting embeds the coordinate field in $\Q_{29}$, which cannot contain $\sqrt2$ since 2 is a nonsquare modulo 29. Thus adjoining $\sqrt2$ gives degree 48. For each value, the coefficient matrix of its successive powers starting at the zeroth, in the power basis in $u$ followed when needed by that basis times $\sqrt2$, has full rank. Modulo $1000003$ the determinants are $95419$ and $197479$ respectively. The script \texttt{double.py} checks the inverses, ranks and factorization. This last step rules out degree loss for the shifted value itself.

\newpage
\section{Unequal slopes and ordered tangent constraints}
We now allow arbitrary fixed rational outer slopes $s_0,s_1$. Keep the prescribed labels and intermediate slopes, put $S=(1-t)s_0+ts_1$, and in Section 1 replace $k_j$ everywhere by
\[
 k_j(t)=\frac{(S(\theta_j)-s_j)S(t)}{1+S(t)^2}.
\]
Write $a_j=1-\theta_j-k_j(t)(1-t)$, $b_j=\theta_j-k_j(t)t$ and
$F_j(t,p)=a_j(t)(1-p)+b_j(t)p$. In this section $p$ is a scalar. We ask for positive strict data with the given slopes. Except in the fixed-direction clause we allow any finite number of blocks.

\begin{thm}
Such data exist if and only if the following test holds for all ordered points $0\le u\le v\le1$ and all ordered pairs of entrants $i,j$, allowing equality:
\[
 \exists\, 0\le q\le p\le1:\quad F_i(u,p)>0,\quad F_j(v,q)>0.
 \tag{OC}
\]
Rational planar blocks with unit weights suffice. If all blocks must have fixed direction, the criterion is instead the existence of one common $p\in(0,1)$ satisfying $F_j(t,p)>0$ everywhere.
\end{thm}

\paragraph{Necessity.}
Fix the weights at one parameter endpoint and denote the tangent line of the outer numerator by $\ell_t(x)=T(t)+(x-t)T'(t)$. Put $A(t)=\ell_t(0)$, $B(t)=\ell_t(1)$. Both are strictly positive by concavity and positivity at the outer rows. Cauchy--Schwarz applied to the entrant vectors gives
\[
 G_j(t)\le \ell_t(\theta_j)-k_j(t)T(t)-T(e_j)
          =a_j(t)A(t)+b_j(t)B(t)-T(e_j).
\]
In particular $k_j(\theta_j)<1$. Since $A'=-tT''\ge0$ and $B'=(1-t)T''\le0$, the ratio $p(t)=B/(A+B)$ is nonincreasing and satisfies every strict inequality. For fixed directions $T$ is affine and the ratio is constant. Conversely, a common ratio can be made rational by compactness. Realize its line $(1-p)(1-t)+pt$ as $T$ using a constant unit block and adjusting the outer intercepts. Give each entrant zero vector and sufficiently small positive intercept. The displayed bound is then equality. Only scheduled mixtures must be nonzero in each block.

\paragraph{An explicit obstruction test.}
First require $\max(a_j(t),b_j(t))>0$ everywhere. A pair fails the order condition precisely when $b_i(u)\le0$, $a_j(v)\le0$ and
\[
 a_i(u)b_j(v)-b_i(u)a_j(v)\le0 .
\]
Indeed the earlier point then gives a strict upper bound on $p$, the later one a strict lower bound on $q$. Comparing those bounds proves the claim. Clearing the positive denominators gives a test in two real variables with rational polynomial inequalities.
\newpage
\paragraph{Sufficiency of (OC).}
For each pair maximize $\min(F_i(u,p),F_j(v,q))$ on the compact triangle $0\le q\le p\le1$. This maximum is continuous in $(u,v)$ by uniform continuity. The minimum over the ordered compact domain and finitely many pairs is therefore positive. Choose rational $\epsilon>0$ smaller than one quarter of that minimum. Shrink the triangle to $\eta\le q\le p\le1-\eta$ for a sufficiently small rational $\eta>0$. Clipping both coordinates preserves order and leaves every pair feasible at margin $2\epsilon$.

Take a fine rational partition of $[0,1]$, with a rational sample $t_h$ in each cell $h$ in increasing order. Choose the mesh so variation of any $F_j$ within a cell is below $\epsilon$, uniformly in the scalar. At each sample the inequalities $F_j(t_h,p)\ge2\epsilon$ cut out closed rational intervals inside $[\eta,1-\eta]$. By the same-point pair tests these intervals intersect, say in $[l_h,r_h]$. For $h\le k$, the pair tests give $r_h\ge l_k$ by comparing the constraints realizing the two extremes. Thus
\[
 p_h=\max_{k\ge h}l_k
\]
is nonincreasing, rational and valid on each entire closed cell at margin $\epsilon$.

On cell $h$ use a positive multiple of $L_h(t)=(1-p_h)(1-t)+p_h t$. Start with multiplier one and choose each next multiplier to match the previous line at their joint. These multipliers are positive rational. At a joint $t$, the logarithmic derivative $(2p-1)/((1-p)(1-t)+pt)$ increases strictly in $p$ (its derivative is the reciprocal squared denominator). Thus slopes do not increase across joints. The resulting positive concave function has the form
\[
 T_0(t)=\beta(t)-\sum_h c_h|t-x_h| ,
\]
where $\beta$ is rational affine, $x_h$ range over genuine slope drops and $c_h$ are half the drops. Every segment line gives strictly positive $a_jA+b_jB$ throughout its closed cell, uniformly by finiteness. At a joint both neighboring tangents and every convex combination satisfy the same lower bound.

Replace each absolute value by $\sqrt{(t-x_h)^2+\delta^2}$ for small rational $\delta>0$. This is realized by the planar block $c_h(t-x_h,\delta)$. The resulting $T_\delta$ converges uniformly. Along any sequence $\delta\to0$, $t_\delta\to t$, its derivatives have only the ordinary slope as limit away from joints, and at a joint every limit lies between the neighboring slopes. Compactness thus preserves a positive uniform tangent margin and positive outer residuals. Use zero entrant vectors and smaller positive entrant intercepts as above. If there are no drops use the fixed construction. This proves the theorem. The proof gives at most one rotating block per genuine drop, without prescribing their number in advance.
\newpage
\section{Three obstructions and a sharp degree-ten witness}
\paragraph{A test at the entrant alone can miss failure.}
Take $S(t)=10t$, $\theta=1/50$, $s_j=-19/5$. Then $k(\theta)=10/13<1$. At $t=1/10$ we have $k=2$ and $(a,b)=(-41,-9)/50$. No positive tangent works.

\paragraph{Separate feasibility need not respect order.}
Let $x=S(t)=4t-2$. Place a right entrant at $19/20$ with slope $-2/5$, and its reflected left entrant at $1/20$ with slope $2/5$. For the right row $k=11x/(5(1+x^2))$. The positive affine numerator $1+2x/5$ works for it alone, since
\[
 (43/25)(1+x^2)-(11/5)x(1+2x/5)>0
\]
by negative discriminant. Its reflection works for the other. At each point the opposite-sign discrepancy gives $k\le0$ for one row, so a pointwise common tangent exists. Yet at $x=1$ the right row requires $B/A>9/5$, while at $x=-1$ the left requires $B/A<5/9$. This violates monotonicity.

\paragraph{One rotating block can be necessary and sufficient.}
Keep $x=4t-2$ and move the right entrant to $11/20$ with slope $-2$, the left to $9/20$ with slope $2$. The right discrepancy is still $11/5$. At $x=1$ the right coefficients are $(7,-11)/40$, requiring $B/A<7/11$. At $x=-1$ the left requires $B/A>11/7$. A constant ratio is impossible.

Use outer intercepts one, entrant intercepts $7/50$, zero entrant vectors and a single unit-weight block
\[
 V=(2/5)(x,1/10),\quad Q=x^2+1/100,\qquad T=1-(2/5)\sqrt Q .
\]
The cap equals $7/50$. By reflection it suffices to analyze the right entrant. Its tangent evaluated at $x=1/5$ exceeds $0.91$ by concavity. For $x\ge0$,
\[
 kT\le \frac{11x(1-2x/5)}{5(1+x^2)}<3/4
\]
by negative discriminant. Thus $G>0.02$, also for $x<0$ where $kT\le0$. This proves feasibility with exactly one rotating block.

For $x\le0$ we have $G>0.77$ and $D\le3.1$. On $[0,1/2]$ the displayed upper envelope increases to $88/125$, and $D\le2$, giving $G/D>0.03$. The endpoint $x=2$ also exceeds $0.03$ (the envelope there is $22/125$).
\newpage
\paragraph{The active sign interval.}
With $H=1+x^2$ the right coefficients are
\[
 a=(20x^2-22x+9)/(20H)>0,\qquad b=11(1-2x)/(20H).
\]
Thus on $[1/2,2]$, $HD=H(1+a-b)=9/10+2x^2=:D_*$.
Writing $G/D=(N+M/\sqrt Q)/D_*$ gives
\[
 N=\tfrac{43}{50}H-\tfrac{11}{5}x,\qquad
 M=\tfrac25\big(\tfrac{11}{5}xQ-(x/5+1/100)H\big).
\]
At $x=7/10$ the ratio is below $0.03$. Hence the right minimum lies strictly inside this interval. The reflected left minimum has the same value. In particular no uniqueness across entrants is claimed.

Set $J(g)=g'D_*-gD_*'$, $L=J(N)$ and $K=QJ(M)-xMD_*$. At the physical stationary point $LQ^{3/2}+K=0$. Consequently its value $z$ satisfies the elimination system
\[
 L^2Q^3-K^2=0,\qquad (zD_*-N)K+MLQ=0.
\]
The script \texttt{unequal.py} verifies the two obstructions, the reflection identities, the inequalities and the following exact certificate. Both the stationary polynomial and the resultant in $z$ are irreducible of degree ten up to scalars. Exactly one value root lies in $(0,0.03)$, with
\[
 0.0266704298011539<R=R_g<0.0266704298011540.
\]
Since $d=1$, $\rho=0$ and $n=1$, the unrestricted upper bound of [1,2] is ten. It is therefore sharp even for these four fixed labels and slopes.

\section{The minimum number of rotating profiles}
Assume $s_0\ne s_1$. Reverse the labels if necessary so that $x=S(t)$ increases from $a$ to $b$. Write $y_j=S(\theta_j)$, $\delta_j=y_j-s_j$ and $h(x)=x/(1+x^2)$. Use the closed pieces $J_-,J_+$ obtained by cutting $[a,b]$ at zero and keeping only pieces of positive length. Normalize each positive affine line by its endpoint sum:
\[
 L_p(x)=\frac{(1-p)(b-x)+p(x-a)}{b-a}.
\]
For each retained piece define the open interval (possibly empty)
\[
 I_\sigma=\{0<p<1:\ L_p(y_j)>\delta_j h(x)L_p(x)
       \text{ for every }j,\ x\in J_\sigma\}.
\]
Openness follows from compactness and convexity from linearity in $p$. Positivity of the line is required on the entire original interval.

\begin{thm}
A single retained piece admits strict data exactly when its interval is nonempty, in which case fixed directions suffice. With two pieces the classification is
\[
\begin{array}{ll}
 I_-\cap I_+\ne\varnothing & \mbox{\normalfont minimum }d=0,\\
 I_-\cap I_+=\varnothing,\quad
 \exists\,p_-\in I_-,\ p_+\in I_+,\ p_->p_+
 & \mbox{\normalfont minimum }d=1,\\
 \mbox{\normalfont otherwise}&\mbox{\normalfont infeasible}.
\end{array}
\]
Every prescribed grouping and rank of Section 2 with $d$ at least the finite minimum is realizable by rational planar data with unit weights.
\end{thm}

\begin{proof}
Use the necessary tangent inequalities of Section 6, now in the $x$ coordinate. On the positive piece let $M=\max h(x)T(x)>0$ and take a maximizer $z>0$. The tangent $L$ of $T$ at $z$ satisfies
\[
 L(x)\le M(x+1/x)\qquad(x>0,\ x\in J_+).
\]
Indeed the convex function on the right dominates $T$ with equality at $z$. The derivative of their difference at $z$ times $x-z$ is nonnegative, including at either endpoint. The supporting line inequality for the convex function gives the claim. Thus $h(x)L(x)\le M$ throughout the piece. For every $\delta_j>0$ we already have $L(y_j)>\delta_j M$ at $z$, and for $\delta_j\le0$ positivity suffices. The same argument under $(x,y_j,\delta_j)\mapsto(-x,-y_j,-\delta_j)$ supplies a tangent for the negative piece. The two normalized parameters obey $p_-\ge p_+$ by Section 6. Fixed directions require a common parameter.

Conversely a common parameter gives an affine solution. For disjoint intervals with an ordered pair, choose rational parameters and rescale both lines to value one at zero. Their slopes $m_\sigma$ satisfy $m_->m_+$ since $m=(2p-1)/(b-(a+b)p)$ is strictly increasing. Put $c=(m_--m_+)/2$. The lower envelope is
\[
 1+\tfrac12(m_-+m_+)x-c|x|.
\]
Each active line satisfies all constraints on its own piece. At zero every intermediate slope gives a positive line by convexity. By the compactness argument of Section 6, replacing $c|x|$ by the norm of $c(x,\epsilon)$ preserves strict margins for small positive rational $\epsilon$. Use zero entrant vectors and sufficiently small positive rational entrant intercepts. This gives one rotating block.

For a prescribed type start with the affine solution without penalties or the one-block solution as the first representative. Add any further representatives as small rational multiples of $(x,\epsilon_i)$ with distinct positive rational offsets different from the first. For repeated members multiply their representative by the Gaussian integers of Section 3 and small positive rational factors. Use similarly scaled constant Gaussian integers for fixed blocks. Assign independent norms to exactly $\rho$ slots as in Section 3. Rational scaling preserves square classes. All added penalties tend to zero in $C^1$ for fixed offsets, so the positive margins persist, including at both endpoints. This also constructs the case of fixed blocks alone.
\end{proof}

\paragraph{A finite decision procedure.}
Clear $1+x^2$ in each inequality to obtain $A(p)x^2+B(p)x+C(p)>0$ with rational affine coefficients. Test both endpoints and, if $A>0$ and the vertex lies strictly inside, require $4AC-B^2>0$. Consequently one may split $(0,1)$ at roots of the endpoint values, $A$, both endpoint derivatives and $4AC-B^2$, ignoring identically zero polynomials when forming cuts. All cuts have degree at most two. Test one rational point per open cell. Openness and convexity recover the exact interval as the open hull of passing cells. With both intervals nonempty the ordered test is $\sup I_->\inf I_+$. Equality fails even if the two closures meet.

\section{A symmetric family with two thresholds}
Let $[a,b]=[-2,2]$ and prescribe $(y_j,\delta_j)=(y,\delta),(-y,-\delta)$ with $0<y<2$ and $\delta\ge0$. Write $r=(\sqrt5-1)/2$. The exact upper threshold is
\[
 U(y)=\begin{cases}
 (2-y)/r &0<y\le r,\\
 y+1/y &r<y<1,\\
 2 &1\le y<2 .
 \end{cases}
\]
Fixed directions suffice for $\delta<2$. Exactly one rotating profile is necessary and sufficient for $2\le\delta<U(y)$, and no strict data exist for $\delta\ge U(y)$.

To see this, normalize at zero and use slopes $-1/2<m<1/2$. Reflection negates the slope, so a common line exists exactly when zero works by convexity. An ordered pair exists exactly when the right piece admits some $m\le0$, by reflecting the left choice if needed. On $[0,2]$, $h(x)(1+mx)$ peaks at $w=m+\sqrt{1+m^2}$ with value $w/2$ by differentiation. Thus the right test reads
\[
 \delta<2(1+ym)/w=y+2/w-y/w^2 .
\]
For $m\le0$ we have $r<w\le1$. The derivative with respect to $w$ is $2(y-w)/w^3$, giving the displayed supremum. Strictness excludes equality even for an attained supremum. For example $y=1/5,\delta=2$ forces opposite strict slope signs at $x=\pm1$. The intervals touch at the excluded zero slope. At $y=4/5,\delta=41/20$ even rotation fails. The two reflected examples with $\delta=11/5$ in Section 7 lie on opposite sides of the upper threshold.

\section{Attaining the degree bound with fixed slopes}
Retain the coordinates of Section 8. On an open interval of constant signs for row $j$, put $H=1+x^2$ and $P=HD_j$, a polynomial of degree at most two. Call the cell regular if the binary quadratic obtained by homogenizing $P$ to degree two has nonzero discriminant. This includes linear $P$ with nonzero slope.

\begin{thm}
Fix a prescribed type with $d\ge1$. Suppose there are real planar unit-weight data with the given labels and slopes, with $d$ distinct rotating groups and the prescribed grouping (no rank condition on this real witness). Require a positive cap and strict support. Suppose all gap minimizers belong to one row $j$ with $\delta_j\ne0$, lie inside one regular cell and give a value below the cap. Then the sharp maxima over rational data of the prescribed type are
\[
 \max[\Q(R_g):\Q]=M=2^{d+\rho}(3d+2),\qquad
 \max[\Q(R):\Q]=\max(M,2^n).
\]
\end{thm}

\begin{proof}
We spell out the bound of [1,2] for use also in Section 16. At a fixed weight endpoint on any cell, put $Y_i^2=Q_i$ for the representative lengths. After multiplying both parts of the ratio by $H$, the numerator has the form $N+\sum_i M_i/Y_i$ over the scale field, with $\deg N\le2$ and $\deg M_i\le3$. Indeed the projected terms use affine scalar products times $H$, while the length terms use $xQ_i$. Fixed directions contribute to $N$ alone. With $J(g)=g'P-gP'$,
\[
 P^2 f'=J(N)+\sum_i\frac{Q_iJ(M_i)-Q_i'M_iP/2}{Y_i^3}.
\]
The respective numerator degrees are at most two and five. In the second term the potential sixth-degree coefficient vanishes by $3-2-1=0$. The sign product of Section 2 gives degree at most $2^d(3d+2)$ over the scale field, including when $d=0$. In fact no nonempty product of distinct $Q_i$ is a square even over algebraically closed constants, by the odd order at a root of one factor. This justifies independence of the signs. A constant ratio can be evaluated at a rational point of its cell. A genuine sign switch cannot minimize, as detailed in Section 16. Endpoint and cap bounds follow as in Section 2.

\paragraph{Choosing the type.}
The witness conditions persist under sufficiently small perturbations preserving grouping: the complement of a smaller open interval around the compact minimizing set has a strict gap. We may thus fix rational outer vectors with the required rank. Indeed choose rational approximations to representative vectors so their squared norms $Q_i$ avoid the roots of $HP$. These exclusions are proper algebraic conditions. Two planar affine vectors of proportional squared length in a rotating group differ by a scaled orthogonal map, by equality of their coefficient Gram matrices after scaling. Approximate that map by a Gaussian integer from Section 3 times a positive rational scalar and a rational orthogonal map, using reflection as needed. The rational unit circle is dense by its line parametrization. For fixed blocks approximate the left length by a rational multiple of the selected Gaussian norm, the direction by a rational unit vector and the positive right-to-left ratio by a rational number. Choosing independent classes in exactly $\rho$ slots realizes the required rank. Freeze the other entrants at nearby rational data. Write $L$ for the scale field, $[L:\Q]=2^\rho$.

\paragraph{The intercept parameters.}
Write $\beta(x)=B+Cx$ and $A=\beta(y_j)-\beta_j$. Take $A,B,C$ and the components of $W_\ell=W_{j\ell}$ as independent parameters. With $Y_\ell=\norm{V_\ell}$ the cell function is
\[
 f=\frac{AH-\delta_j x(B+Cx)+
 \sum_\ell(\delta_j xY_\ell-H\langle V_\ell,W_\ell\rangle/Y_\ell)}{P}.
\]
The three intercept coefficients in the numerator span all quadratics. For $J(g)=g'P-gP'$ the family $J(g)$ over quadratic $g$ has no common finite zero: off $P=0$ use a linear polynomial vanishing at the test point, and at a root use $g=1$. Some $J(g)$ has degree two since $P$ is nonconstant. Choose a rational basis of quadratics whose first member $g$ has $J(g)$ of degree two and nonzero at all roots of $H P\prod_i Q_i$. Only finitely many proper linear conditions are excluded.

\paragraph{Counting poles.}
Let $U$ be the coefficient of $g$ in this new basis and $K$ the field over $L$ generated by the remaining independent parameters. On the smooth projective curve with field $\mathcal T=K(x,\sqrt{Q_1},\ldots,\sqrt{Q_d})$, solve $P^2 f'=0$ for $U=U_*$. Each zero of $J(g)$ gives a pole of its full multiplicity on every sheet, since another intercept coefficient survives there. At each root of $Q_i$ a representative discrepancy parameter contributes a pole of order three: some component of $V_i$ is nonzero there, $HP$ is nonzero, and differentiation of $1/\sqrt{Q_i}$ gives the cubic denominator. Independence of parameters prevents cancellation. Fixed directions simplify to affine lengths and constant projections. There are no further finite poles. At infinity the numerator of $f$ has a Laurent expansion starting at degree at most two on each sheet, so applying $J$ gives growth at most quadratic, canceled by the degree of $J(g)$. At each simple root of one $Q_i$, only that square root ramifies, with local parameter $\sqrt{Q_i}$, giving $2^{d-1}$ geometric points. At infinity all orders of the quadratics are even, giving $2^d$ unramified points. Hence the pole count is
\[
 [\mathcal T:K(U_*)]=2\cdot 2^d+3(2d)2^{d-1}.
\]

\paragraph{Recovery and specialization.}
Use the original parameters $A,B,C,W$ after substitution of $U_*$, and let $F$ be their field over $\Q$. They remain independent over $L$ since $U_*$ is nonconstant. For the stationary value $v$, parameter derivatives belong to $F(v)$ by implicit differentiation. Stationarity gives
\[
 \partial_B v=-\delta_j x/P,\qquad
 \partial_C v=-\delta_j x^2/P,\qquad
 \nabla_{W_\ell} v=-HV_\ell/(P Y_\ell).
\]
In detail, if $p(v)=0$ is the minimal equation, then for an independent parameter $t$ one has $\partial_t v=-(\partial_t p)(v)/p'(v)$, where $\partial_t p$ differentiates coefficients. The derivation extends uniquely to the separable function field extension. In differentiating $f$, the term multiplying $\partial_t x$ vanishes by the stationary identity. Thus $x=\partial_C v/\partial_B v$ in the function field. This division is made before specialization and imposes no condition that an individual minimizing coordinate be nonzero. The remaining derivatives recover every length and therefore all scale roots. This proves $\mathcal T=F(v)$ and gives degree $M$.

For specialization we can exclude stationary points at the finitely many real zeros of $J(g)$ in the cell by avoiding proper affine hyperplanes in the other parameters, by the same surviving coefficient argument. The minimal polynomial identity after substituting $U_*$ holds on every sheet after clearing denominators: these involve only coefficient denominators, $J(g),P$ and the rotating roots, after fixed directions are simplified. Reduction in the independent squarefree basis gives identically zero coefficients. Hilbert irreducibility with real approximation [3], as in [2, Section 3], now gives rational parameters inside the witness neighborhood retaining degree $M$ and avoiding the excluded loci. Every actual minimizing point is stationary there, so $R_g=R$ attains this degree. No uniqueness hypothesis is needed.

Finally, to attain the cap degree independently, retain feasible rational outer data and replace every entrant by sufficiently small vectors and intercepts. The zero entrant limit has strictly positive gaps by the tangent inequality of Section 6 applied to the original data. On one entrant choose $n$ small lengths in independent square classes by Section 3 and a rational intercept just above their sum. Give the others zero vectors and small positive intercepts. The chosen residual can be made smaller than all other residuals and gap ratios. Its conjugates are distinct by independence of the square roots, giving degree $2^n$.
\end{proof}

\section{Sharpness throughout the symmetric family}
\begin{thm}
For the rational symmetric family of Section 9 with $0<\delta<U(y)$, the two maxima of Theorem 4 hold for every prescribed type with $d\ge1$.
\end{thm}
\begin{proof}
Choose $-1/2<m<0$ so the right test is strict and put $w=m+\sqrt{1+m^2}$. Such choices form a nonempty open set by Section 9. Avoid the finitely many $w$ where either sign coefficient vanishes. For the right row the four possible polynomials $P$, in order $++$, $--$, $+-$, $-+$, are
\[
 2H-\delta x,\quad \delta x,\quad
 (1-y/2)H+\delta x^2/2,\quad (1+y/2)H-\delta x^2/2 .
\]
The first three are regular since $0<\delta<U(y)<4$. The last could fail only for $\delta=2+y$. This forces $y<1/2$ since $U$ is nonincreasing and $U(1/2)<5/2$. But then at $w>r$,
\[
 a_j-b_j=\tfrac12(\delta w^2/(1+w^2)-y)>0
\]
because $2r^2/(1+r^2)>1/2$. Hence the last sign pattern cannot occur there.

Use the limiting numerator $T=1+m|x|$ and zero entrant vectors. Before subtracting the right intercept the tangent expression on the positive side is
\[
 1+my-\delta h(x)(1+mx).
\]
It has a unique minimum $b_*=1+my-\delta w/2>0$ at $w$. On the negative side the expression is at least $1-my$, and at the joint every limiting tangent gives at least $1+my>b_*$. Smooth as in Section 8. The minimum before subtracting the intercept tends to $b_*$ and all its minimizers approach $w$, by compactness and the stated tangent bounds. The left row is its reflection. Fix sufficiently small smoothing and give the left row half this common positive minimum as intercept. Give the right row the minimum minus a small positive $\eta$. As $\eta$ decreases to zero the cap stays bounded away from zero, the right ratio at a minimizer of the unshifted expression tends to zero and all ratios outside the chosen right cell stay uniformly positive. This supplies the witness of Theorem 4. Extra blocks of any prescribed grouping may be added with sufficiently small scales as in Section 8.
\end{proof}

\paragraph{An explicit degree-32 certificate.}
In the rotating example of Section 7 add a second unit-weight block $(x,1/5)/1000$ with zero entrant vectors. Keep the right intercept and change the left one to $1/10$. The left gap at the reflected point is larger by $1/25$ with identical denominator. The new term changes each unshifted gap by less than $0.003$ by Cauchy--Schwarz. Using the sharper lower bound $1-(2/5)\sqrt{0.05}$ for the original tangent at the right label, the same interval bounds as in Section 7 still exclude $x\le1/2$ and $x=2$ for the right minimum. Its ratio at $7/10$ is below $0.03$ and the cap is $1/10$.

On this cell write $f=(N+\sum_i M_i/\sqrt{Q_i})/D_*$ as in Section 7, adding $Q_2=x^2+1/25$ and $M_2=(\delta xQ_2-H(x/5+1/25))/1000$. With $L=J(N)$ and $K_i=Q_iJ(M_i)-xM_iD_*$, put $u_i=K_i/Q_i^{3/2}$ and $B_i=u_i^2$. Stationarity gives
\[
 (L^2-B_1-B_2)^2=4B_1B_2,\qquad 2Lu_i=B_{3-i}-B_i-L^2 .
\]
The reduced polynomial has degree 32 and is irreducible. Recover the value by replacing $1/\sqrt{Q_i}$ with $Q_i u_i/K_i$. The script \texttt{sharp.py} checks invertibility and reduces the powers $1,f,\ldots,f^{31}$ in the coordinate basis modulo 1009. The determinant is 700 modulo 1009, proving independence over $\Q$. Thus the actual radius has degree 32. Of the four real coordinate roots in $(1/2,2)$, only one satisfies $u_i/K_i>0$ for both indices. Indeed the recovered $u_i$ sum to $-L$ and square to $B_i$, so these sign tests select the positive sheet. Rational interval evaluation gives
\[
 0.0270560387116633<R=R_g<0.0270560387116634 .
\]

\section{Vanishing slope corrections}
Suppose $k_j(t)\equiv0$ for every entrant. This includes unequal outer slopes with $s_j=S(\theta_j)$ throughout. For equal outer slopes $s$, it includes both $s=0$ with arbitrary intermediate slopes and $s\ne0$ with all slopes equal. In all cases $D_j=2$.

\begin{thm}
For every prescribed type of Section 2, strict data exist. The sharp maxima are
\[
 M_0=2^{d+\rho}\max\{1,3d-2\},\qquad
 \max[\Q(R_g):\Q]=M_0,\quad
 \max[\Q(R):\Q]=\max(M_0,2^n).
\]
For $d\ge1$ an interior stationary coordinate on a nonconstant row at a weight endpoint has degree at most $M_0/2$. The gap maximum can be attained below the cap at a unique minimizing row and interior coordinate by rational planar data with unit weights.
\end{thm}
\begin{proof}
At one weight endpoint group the projections as in Section 2. The ratio and its derivative take the form
\[
 2f=A-\sum_{i=1}^d g_i/y_i,\qquad
 2f'=\sum_i h_i/y_i^3,\qquad
 h_i=Q_i'g_i/2-Q_i g_i',\quad y_i^2=Q_i .
\]
Here $A$ absorbs fixed projections, the coefficients belong to the scale field $L$, and $g_i$ is affine. The quadratic terms in $h_i$ cancel. After multiplication by $\prod_i y_i^3$ each sign factor has growth at most $3d-2$ at infinity. The product over all signs is polynomial and nonzero on a nonconstant row by independence of the radicals. As in Section 2 the conjugate tuples count with multiplicity, bounding the value degree by $M_0$. At each conjugate coordinate at least two factors vanish, since simultaneous sign reversal negates the derivative and all lengths are nonzero. This gives the coordinate bound. Endpoints and constant rows require at most $2^{d+\rho}$, and the cap at most $2^n$.

\paragraph{The real minimum.}
Use the prescribed vectors of Section 3 with $u=t-1/2$, unit weights and constant outer intercept $B$. Choose one entrant and put $\beta_j=B-2$. Give the first representative $V_1=(r_1,u)$ discrepancy $W_1=(1,0)$ and all other blocks zero discrepancy on that row. Then
\[
 2f=2-r_1/\sqrt{r_1^2+u^2}.
\]
The minimum at zero is unique and has positive second derivative. For other entrants take zero discrepancies and intercepts $B-4$. Choosing $B$ large gives all residuals above two. An open box in all chosen-row discrepancy coordinates preserves the strict interior minimum below the cap by compactness away from zero and strict convexity near zero.

\paragraph{Degree of the stationary equation.}
Let $U$ be the second component of $W_1$, and let $K$ be $L$ with all remaining chosen-row discrepancy components adjoined as independent variables. The coefficient of $U$ in $2f'$ is $-r_1^2/y_1^3$. On the smooth projective curve of $\mathcal T=K(u,y_1,\ldots,y_d)$, solve $2f'=0$ for $U=U_*$. At the first pair of branch values multiplication by $y_1^3$ removes the poles. At every other branch value the corresponding first discrepancy component contributes a pole of order three, since $r_i u$ is nonzero there. These parameters are independent, so the poles persist. At each of the $2^d$ unramified points above infinity the pole is simple: growth is at most linear, and the first component of $W_1$ has coefficient $u/r_1$. No other poles occur. Thus
\[
 [\mathcal T:K(U_*)]=3\cdot 2(d-1)2^{d-1}+2^d=(3d-2)2^d .
\]
In particular the argument includes $d=1$.

\paragraph{Recovering the value field.}
Write $F$ for the rational field generated over $\Q$ by the discrepancy components after substitution, and $v$ for the stationary value. These parameters are independent over $L$ since $U_*$ is nonconstant. As in Section 3, separability and stationarity give
\[
 \nabla_{W_\ell}v=-V_\ell/(2\norm{V_\ell})\in F(v)^2.
\]
The second component divided by the first for the first representative gives $u/r_1$. All lengths, hence the scale roots and all $y_i$, follow. Therefore $F(v)=\mathcal T$ and the constant extension contributes $2^\rho$. Hilbert irreducibility with real approximation [3] applies as in Section 10. After clearing coefficient denominators the substitution uses only nonzero constants and rotating roots in denominators, so the minimizing branch satisfies the identity. This attains degree $M_0$.

For $d=0$ use constant Gaussian vectors as in Section 3 and set $W_\ell=V_\ell$ at the chosen row. Choose a rational intercept difference slightly above the sum of the lengths. Its gap has degree $2^\rho$ by independent sign changes. The other rows can again have gap four, with $B$ large. Finally the small-entrant construction at the end of Section 10 applies unchanged: its strict limiting gaps use only the original positive residuals and the tangent inequality. This attains cap degree $2^n$.
\end{proof}

\section{A coordinate of degree eight with two different value degrees}
Use one entrant at $t=1/2$ and slopes $-1,0,1$ in label order. Take outer intercepts 20, entrant intercept 18 and $u=t-1/2$. With unit weights use the first $d=2$ or $3$ vectors $V_i=(i,u)$ and discrepancies
\[
 W_1=(1,0),\qquad W_2=(1/20,1/10),\qquad W_3=(1/30,1/10).
\]
Thus $Q_i=i^2+u^2$, $g_1=1$, $g_2=g_3=(1+u)/10$. The cap exceeds one since the individual row lengths are bounded by $2,3,4$ respectively. The sum of projections is at most $1+3/40+1/20<2$. The ratio at zero is below one. The derivative numerators are
\[
 h_1=u,\qquad h_2=u/10-2/5,\qquad h_3=u/10-9/10 .
\]
The derivative is strictly negative on the negative half. On the positive half each term increases, by the sign of $Q_i h_i'-3u h_i$, and the sum changes sign. These statements still hold on replacing $W_2$ by $(0,1/10)$ for $d=2$, which changes $g_2$ to $u/10$ and $h_2$ to $-2/5$.

Put $s_i=h_i/y_i^3$, $A_i=s_i^2$. At the minimum $\sum_i s_i=0$, hence the coordinate satisfies
\[
 A_1-A_2=0\quad(d=2),\qquad
 (A_1-A_2-A_3)^2-4A_2A_3=0\quad(d=3).
\]
For $z=2(1-R)$ we have
\[
 z^2=\sum_i g_i^2/Q_i+
 \sum_{i<j}\frac{g_i Q_i g_j Q_j}{h_i h_j}
 \left(\sum_k A_k-2A_i-2A_j\right)
\]
by squaring $z=\sum_i g_i Q_i s_i/h_i$. The script \texttt{zero.py} checks denominator coprimality, coordinate irreducibility and the resultant in $z$. The radius brackets are obtained separately by derivative bisection and monotone bounds on each numerator and length.

\begin{center}
\begin{tabular}{lrrc}
Data & $\deg u$ & $\deg R$ & Strict bounds for $10^{15}R$\\ \hline
Two groups & 8 & 16 & $(474381971384953,474381971384954)$\\
Three groups & 28 & 56 & $(456618564667297,456618564667298)$\\
Modified two groups & 8 & 8 & $(499374216051408,499374216051409)$
\end{tabular}
\end{center}
The first two value resultants are irreducible. In the modified example both the coordinate equation and the expression for $z^2$ are even in $u$. Hence $z^2\in\Q(u^2)$ with $[\Q(u^2):\Q]=4$, giving degree at most eight for $z$. The resultant is the square of an irreducible octic up to a scalar. A unique interior minimum of full coordinate degree therefore need not give full value degree.

\section{A double root of the cell denominator}
Use the increasing slope coordinate $x\in[a,b]$ of Section 8 and fix one entrant with $y=S(\theta)$ and $\delta=y-s_j\ne0$. Put $m=(a+b)/2$. A cell is an open interval with fixed signs of $a_j,b_j$ as defined in Section 6. We classify the binary quadratic associated to $P=(1+x^2)D_j$. A double root may be outside the cell, including at infinity. In fact $P>0$ on the closed cell.

\paragraph{Testing the four signs.}
For $++$ we have $P=2H-\delta x$, hence a double root precisely for $\delta^2=16$. For $--$ we have $P=\delta x$, always regular. For $+-$ and $-+$ respectively put
\[
 (c,\lambda)=(b-y,\delta/(b-y)),\qquad
 (c,\lambda)=(y-a,-\delta/(y-a)).
\]
Direct expansion gives
\[
 P=\frac{2c}{b-a}\{1-\lambda m x+(1+\lambda)x^2\}.
\]
Thus the double-root test is $\lambda^2m^2=4(1+\lambda)$. The expression in braces then equals $(1-\lambda m x/2)^2$, including the constant case $m=0,\lambda=-1$. The sign inequalities still have to be checked on the proposed cell.

\begin{thm}
On a double-root cell the degree of any stationary value of a nonconstant gap ratio is bounded by
\[
 M_{\rm dbl}=2^{d+\rho}(3d+1).
\]
A constant ratio also satisfies this value bound. If the real witness assumptions of Theorem 4 hold with a double-root cell in place of a regular one, the bound is sharp among data whose gap minimum occurs inside that cell below the cap. The same assertion holds for $d=0$ with fixed directions only.
\end{thm}
\begin{proof}
Write $P=c_0\ell^2$ with positive rational $c_0$ and rational affine $\ell$, allowing $\ell=1$. On the cell write $f=F/P$ with $F=N+\sum_i M_i/y_i$, $\deg N\le2$, $\deg M_i\le3$ as in Section 10. Here $y_i^2=Q_i$ are the rotating roots. Differentiate after removing the common factor:
\[
 c_0\ell^3 f'=\mathcal D F,\qquad
 \mathcal D g=\ell g'-2\ell'g,\qquad
 \mathcal D (M_i/y_i)=
 \frac{Q_i\mathcal D M_i-\ell Q_i'M_i/2}{y_i^3}.
\]
The polynomial part has degree at most one. The radical numerator has degree at most four: for nonconstant $\ell$ the potential fifth-degree coefficient cancels by $3-2-1=0$, and for constant $\ell$ the claim follows directly. Clearing the cubic root denominators and taking the product over signs now gives at most $2^d(3d+1)$ over the scale field. The conjugate multiplicity argument of Section 2 applies on this cell, including at a multiple stationary point. A constant ratio may be evaluated at any rational point of the cell.

For sharpness use the rational approximation of the outer vectors and the independent parameters of Section 10. The map $\mathcal D$ sends quadratics onto all affine polynomials: for nonconstant $\ell$ the images of $1,\ell$ span them, while for constant $\ell$ it is ordinary differentiation up to scale. The three intercept coefficients span the quadratics because $\delta\ne0$. Choose the first basis member $g$ with $\mathcal Dg=x-r$ for a rational $r$ outside $[a,b]$ avoiding all zeros of $\ell H\prod_i Q_i$. Solve the reduced stationary equation for this coefficient. At $r$ another intercept parameter survives, giving a simple pole on each sheet. Each rotating branch still gives a pole of order three since $\ell H$ is nonzero there and a representative component survives. At infinity $\mathcal DF$ with the first parameter set to zero grows at most linearly, and division by $x-r$ removes that growth. The pole degree is
\[
 2^d+3d\,2^d.
\]
The recovery formulas of Section 10 are unchanged, as they differentiate the value itself. The substituted equation introduces no new real denominator zero in the cell since $r$ is outside the interval. The same specialization argument therefore supplies the full degree including $2^\rho$. For $d=0$ the curve is the line, the only pole is at $r$, and the fixed projections recover the scale field as before.
\end{proof}

\section{Two different sharp bounds for the same slopes}
Take one entrant and set
\[
 a=13/20,\quad b=17/20,\quad y=33/50,\quad
 \theta=1/20,\quad \delta_0=38/25.
\]
The intermediate slope is $y-\delta_0=-43/50$. Use a single unit-weight block $V=e(2,x)$ and zero entrant vector. Denote the affine outer intercept by $B(x)$ and the entrant intercept by $\beta_j$. Write $Q=4+x^2$. The gap is
\[
 G=B(y)-\beta_j-\delta x B(x)/H+
 e\left(\delta x\sqrt Q/H-(4+xy)/\sqrt Q\right).
\]

\paragraph{A minimum on the mixed-sign cell.}
Choose $B=1-7x/24$, $e=10^{-5}$, $\beta_j=19/80-10^{-4}$ and $\delta=\delta_0$ or $\delta_0\pm10^{-5}$. With $e=0$ and $\delta=\delta_0$ the reference gap is
\[
 10^{-4}+\frac{76(x-3/4)^2}{75H}.
\]
In all three tests $3/5<k<4/5$ by endpoint evaluation and monotonicity. Thus $1\le D_j<3$ by the triangle inequality. The gap differs from the reference by less than $5e$ since $\sqrt{4+y^2}+(4/5)\sqrt{4+b^2}+b<5$. This ensures positivity. Outside $(0.72,0.78)$ the ratio exceeds
\[
 (10^{-4}+(76/75)(0.03)^2/2-5e)/3>10^{-4}+5e,
\]
which exceeds the ratio at $3/4$. The cap is above $1/5$. Throughout this smaller interval $a_j>0$ and $b_j<0$, since $t>1/3$ and $k<4/5$. For $\delta_0$ the denominator is $P=(19/10)(1-3x)^2$. Its root $1/3$ is outside the original interval. Both neighboring discrepancies give regular cells.

\paragraph{A regular minimum without moving the slopes.}
Keep $\delta=\delta_0$ and instead take
\[
 B=1+(y^2-1)x/(2y),\qquad
 e=10^{-9},\qquad \beta_j=B(y)-\delta_0 y/2-10^{-7}.
\]
Now the reference gap is $10^{-7}+\delta_0(x-y)^2/(2yH)$. The error is below $5e$. Outside $|x-y|<1/500$ the ratio exceeds
$(10^{-7}+\delta_0/(4y\cdot500^2)-5e)/3>10^{-7}+5e$.
The cap again exceeds $1/5$. Inside this interval $t<0.06$, so $kt<\theta$ and both signs are positive. The denominator $2H-\delta_0x$ is regular.

\newpage
\paragraph{Exact certificates.}
Write $G/D_j=(N+M/\sqrt Q)/P$ with $N=H(B(y)-\beta_j)-\delta xB(x)$ and $M=e(\delta xQ-(4+xy)H)$. Form $L=J(N)$ and $K=QJ(M)-xMP$ with $J(g)=g'P-gP'$. In the double-root case divide both by $1-3x$. The script \texttt{repeated.py} tests irreducibility of the coordinate polynomial $L^2Q^3-K^2$ and of its value resultant with $(zP-N)K+MLQ$. It checks coprimality, isolates roots in the indicated interval and retains exactly one with $LK<0$, restoring the unsquared equation. Rational interval evaluation gives the following bounds.

\begin{center}
\begin{tabular}{llrr}
Signs & $\delta$ & $\deg x=\deg R$ & $\lfloor 10^{18}R\rfloor$\\ \hline
$+-$ & $1.51999$ & 10 & 51704102383252\\
$+-$ & $1.52000$ & 8 & 49732582269526\\
$+-$ & $1.52001$ & 10 & 47760978191374\\
$++$ & $1.52000$ & 10 & 76364736482
\end{tabular}
\end{center}

\paragraph{Consequence for arbitrary types.}
For the two central-slope constructions one may first omit the rotating penalty, keeping the same strict localization bounds. Add any prescribed type with small positive scales as in Section 8. The two witness conditions persist. Thus for these same labels and slopes and every $d\ge1$, the mixed cell admits sharp degree $2^{d+\rho}(3d+1)$ while the regular cell admits $2^{d+\rho}(3d+2)$. In particular the double root alone does not lower the maximum over all data with these slopes.
\section{An exact decision rule for asymmetric lists}
Fix rational unequal outer slopes, the rational entrant data $(\theta_j,s_j)$ and a type $(n,d,\rho)$ with the prescribed grouping. First check feasibility by Section 8: the type must allow at least the minimum number of groups. Assume it does. Put
\[
 E=2^{d+\rho},\qquad Z=E\max(1,3d-2),\qquad
 B_{\rm dbl}=E(3d+1),\qquad B_{\rm reg}=E(3d+2).
\]
The following tests involve no number-field constraints. In particular we do not ask for an irreducible polynomial in the decision step.

\paragraph{The two tests.}
Use real intercepts, unit weights and exactly $d$ planar rotating representatives with pairwise nonproportional squared lengths, no fixed blocks. For $d=0$ use empty sums in this auxiliary model. Require strict positivity of every row residual and strict support everywhere. For a chosen $j$ with $\delta_j\ne0$ and a chosen open cell $I$ of that row, ask whether there are such data and some $z\in I$, $r>0$ satisfying
\[
 G_j(z)=rD_j(z),\qquad
 G_i(x)\ge rD_i(x)\quad(a\le x\le b,\ \text{every }i).
 \tag{G}
\]
Test (C) adds $\tau>r$. Ties in (G) are intentional. Use maximal sign intervals, keeping a zero with no sign change inside the same interval. Classify the cell as regular or double-root by Section 14.

\begin{thm}
For the gap radius start with $E$, include $Z$ if any $\delta_j=0$, and include $B_{\rm reg}$ or $B_{\rm dbl}$ for each corresponding cell passing (G). The largest included number is exactly the maximum degree of $R_g$.

For the capped radius use the same rule with (C) and also include $2^n$. The result is exactly the maximum degree of $R$. Both rules are decidable by real quantifier elimination.
\end{thm}

\begin{proof}
We first reduce the real parameter space.\par
At a minimizing weight endpoint, freeze the weights there and absorb positive weights into the vectors. A block of weight zero at that endpoint can be omitted. No ratio of zero lengths is formed. This keeps the gaps at that endpoint and can only increase the cap relative to the original two-endpoint minimum. Project the entrant vectors onto the span of their two outer vectors in each block. This leaves all gaps unchanged and does not decrease any residual.

For a fixed direction write the block as $p(x)e$ with unit $e$ and affine $p>0$. Subtract $p$ from the outer intercept function and $\langle e,v_j\rangle$ from each entrant intercept, then delete the block. The outer numerator and gaps are unchanged, and the entrant residuals do not decrease. A rotating group can be written $c_\ell O_\ell V$ with positive scales and orthogonal maps by the Gram matrix argument of Section 10. Replace the group by
\[
  \left(\sum_\ell c_\ell\right)V,\qquad
  v_j^{\rm new}=\sum_\ell O_\ell^{\mathsf T}v_{j\ell}.
\]
Indeed the group projection before merging is
\[
 \sum_\ell\frac{\langle V(x),c_\ell V(y_j)-O_\ell^{\mathsf T}v_{j\ell}\rangle}{\norm{V(x)}}.
\]
This is the projection after merging. The outer norms add exactly and $\norm{v_j^{\rm new}}\le\sum_\ell\norm{v_{j\ell}}$. This leaves at most $d$ representatives. Rank need not survive this real reduction. Only the reverse construction imposes the rank, after the strict localization step.

\paragraph{Isolating a tied cell.}
For a nonzero discrepancy, a prescribed change $p+qx+ux^2$ in $HG_j$ can be made by changing $(A,B,C)$ of Section 10 by
\[
 \left(p,-q/\delta_j,(p-u)/\delta_j\right).
\]
Here $A$ is controlled independently by the entrant intercept. Choose the change $\epsilon(x-z)^2$ with $\epsilon>0$ small. The target ratio remains $r$ at $z$ and is strictly larger everywhere else. The induced changes of other gaps are uniformly $O(\epsilon)$. Decrease their entrant intercepts by sufficiently large constant multiples of $\epsilon$ to put them strictly above $rD_i$. This preserves positivity and, for (C), the strict cap inequality. Consequently the minimum is separated from the complement of a compact neighborhood of $z$ inside $I$. Small perturbations keep all minimizers in this cell and on this row. Missing groups after compression can now be added with small positive scales and distinct profiles. Use zero entrant vectors in those groups. The projections and norm terms of each added group tend uniformly to zero with its scale. After addition, take a new minimizing point and value in the same cell for the test. The original $z,r$ need not persist. This proves that any original interior minimizer with nonzero discrepancy provides the corresponding test, including when some weights vanish.

Conversely isolate a test solution in the same way, split each representative and its entrant vectors into positive proportional parts with fractions summing to one, and add any required fixed blocks at small scale. Section 10 allows rational approximations of precisely the prescribed scale rank. Openness here is relative to the prescribed grouping. First fix the rational outer vectors. There is then a genuine open box in the remaining intercept and discrepancy parameters. This box supplies the witness needed for Theorem 4 or 7. For (G) drop just the below-cap requirement from their proofs: the value-field and specialization arguments use only the gap minimum and strict row positivity. For regular cells with $d=0$ the argument of Section 10 works on the line: the two zeros of $J(g)$ counted with multiplicity contribute degree two, and the fixed projections recover the scale field. For (C) the same construction keeps the gap strictly below the cap. In either case the excluded coefficient and discriminant loci are removed before rational specialization. For fixed outer vectors, zeros of the coefficient used to solve the stationary equation contribute only finitely many additional pointwise exclusions as in Section 10. No derivative of a specialized algebraic number is used.

\paragraph{The upper bounds.}
Endpoint degrees are at most $E$. For a zero-discrepancy row the bound $Z$ follows from Section 12 applied just to that row. For a switch, the jump of the derivative of $G/D$ is $-G(D'_+-D'_-)/D^2<0$, even for simultaneous switches. A tangential zero does not switch signs. For a nonzero discrepancy, compression and isolation therefore give the required test whenever the winner is interior. The degree bound used for that winner is applied to the original rational instance, before compression. Thus a change of rank during compression cannot weaken the bound. For $R$ a tie with the cap already has degree at most $2^n$.

\paragraph{Attaining the baseline degrees.}
The cap degree $2^n$ is available by Section 10. If a zero-discrepancy row exists and $d\ge1$, take feasible unit-weight data and replace that entrant. At any chosen interior $z$ put $W_1=\epsilon V_1(z)/\norm{V_1(z)}$ for a rotating representative, put all other discrepancies of this row equal to zero and take $\beta_j=\beta(y_j)-2\epsilon$. Its gap is at least $\epsilon$, with equality only at $z$ since the rotating direction is injective. The entrant residual tends to $T(y_j)>0$. For small $\epsilon$ this row wins below the cap. Section 12 applies in a neighborhood of this witness: approximate the outer vectors if necessary using the following observation. For a general affine rotating representative $V_1=v+wx$, choose a discrepancy direction whose derivative numerator $h_1$ is a nonzero constant. Such a direction exists since the map from discrepancies to affine $g_1$ is invertible and $g_1\mapsto Q_1'g_1/2-Q_1g_1'$ is invertible for a nonsingular quadratic. Indeed for $Q_1=ax^2+bx+c$ the determinant in the bases $(1,x)$ is $ac-b^2/4>0$. A second direction supplies the linear numerator. This reproduces the pole count and recovery of Section 12, using the ratio of two components of $V_1$ as an invertible fractional linear coordinate. Thus $Z$ is attained even with other, nonzero discrepancies present.

It remains to justify $E$ when no larger candidate is included. For the capped rule $2^n\ge E$ already suffices. For the gap rule arrange that every endpoint ratio has degree $E$. Start from feasible real planar data. In addition to the $\rho$ independent scale classes choose $2d$ further independent Gaussian norm classes, one per representative at each endpoint, by Section 3. Approximate both endpoint vectors separately by rational multiples of the selected Gaussian integers rotated by rational orthogonal maps. Use the group and fixed-block construction of Section 10. Strict feasibility and type persist. At either endpoint the square classes of all block lengths squared span rank $d+\rho$: the representative classes give $d$ generators and division recovers every scale class. Each nontrivial sign automorphism of the endpoint field changes some length. Its action on the gap ratio is nontrivial as a function of the independent entrant vectors, since the corresponding projection coefficient changes sign. Avoid the finitely many proper affine equalities by a small rational perturbation. This gives the claimed degree simultaneously at both endpoints for every row.

If a winning nonzero-discrepancy row minimizes inside a cell, its test has passed. When the returned bound is $E$, any such passed test of degree $E$ already proves attainment. A winning zero-discrepancy row with $d=0$ is constant. With $d=1$ its degree $Z=E$ was settled above. All remaining winners must therefore occur at endpoints.

\paragraph{Decidability.}
There are finitely many sign intervals with algebraic boundaries. Require strictly positive scheduled lengths and nonnegative entrant lengths, including zero, in the squared-norm equations. Then split absolute values by signs and clear positive denominators. Rotation is a nonzero planar determinant and different profiles are detected by nonzero minors of their coefficient pairs. The resulting sentences use real polynomial conditions with existential data and a universal interval variable. Real closed field quantifier elimination decides them. This is a finite characterization, with no efficiency claim.
\end{proof}

\section{An unavoidable loss at fixed asymmetric slopes}
The decision rule separates the existence of a double root from the necessity of using its cell. Take
\[
 a=-1/20,\quad b=-1/100,\quad y=-3/100,\quad
 \theta=1/2,\quad 3\le\delta\le5
\]
with one entrant of slope $y-\delta$ and rational $\delta$. Since $k<0$ throughout, both signs are positive and there is only one cell. Its denominator $P=2H-\delta x$ is regular except at $\delta=4$, where $P=2(x-1)^2$.

\begin{thm}
For this family and every prescribed type with $d\ge1$, the sharp gap degree is
\[
 \begin{cases}
  2^{d+\rho}(3d+1)&\delta=4,\\
  2^{d+\rho}(3d+2)&\delta\ne4 .
 \end{cases}
\]
The sharp capped degree is the larger of the displayed number and $2^n$.
\end{thm}
\begin{proof}
Use unit weights, outer intercept one, entrant intercept $3/5$, and
\[
 V=(x-y,h),\quad h=1/500,\quad W=(0,3/10),\qquad Q=(x-y)^2+h^2.
\]
The cap exceeds $3/10$ and
\[
 G=2/5-\frac{3h}{10\sqrt Q}-k(1-\sqrt Q)\ge1/10,\qquad
 2\le D_j=2-k\le9/4.
\]
At $y$ the ratio is below $1/8$ since $-k(y)<3/20$. For $|x-y|\ge1/100$ the projection is below $3/50$, giving a ratio above $(17/50)/(9/4)>1/8$. Thus (C) passes and remains true after adding small groups. Theorem 8 yields both claims.
\end{proof}

\paragraph{An explicit octic.}
At $\delta=4$ write the ratio as $(N+M/\sqrt Q)/P$ with $N=2H/5-4x$ and $M=4xQ-3hH/10$. Set $J(g)=g'P-gP'$ and
\[
 L=J(N)/(x-1),\qquad K=(QJ(M)-(x-y)MP)/(x-1).
\]
The script \texttt{forced.py} verifies that $L^2Q^3-K^2$ and its value resultant with $(zP-N)K+MLQ$ are irreducible octics up to scalars. Exactly one root in the localized interval has $LK<0$, and rational bounds give
\[
 0.103574769237137137<R=R_g<0.103574769237137138.
\]

\paragraph{Why the cap test is separate.}
On this negative interval at $\delta=4$, fixed directions alone cannot give a nonconstant interior minimum below the cap. Write $T=B+Cx$ and $G=A-4xT/H$. At such a minimum $v$ of value $r$ the quadratic $AH-4xT-rP$ must be $c(x-v)^2$ with $c>0$. Comparing coefficients gives $T(v)=r+cv(1+v^2)/4<r$. But $T(v)\ge\tau$ by affinity, contradicting $r<\tau$. This argument concerns the location of a minimizer, not an additional reduction of the capped degree.

\section{A one-variable audit for fixed directions}
For $d=0$ the tests of Theorem 8 can be checked without general quantifier elimination. In the compressed model let $T$ be the affine outer numerator. For an affine function $L$ put
\[
 U_i(L)=H L(y_i)-\delta_i xL(x).
\]
Let $\sigma$ run over the four affine functions taking values $\pm1$ independently at $a,b$. Then
\[
 P_{i,\sigma}=H+U_i(\sigma),\qquad HD_i=\max_\sigma P_{i,\sigma}.
\]
Fix $j$ with $\delta_j\ne0$ and let $\sigma$ be active on the proposed open cell. For $z$ in that cell put
\[
 L_z(x)=\frac{2z+(z^2-1)x}{\delta_j},\qquad
 \eta_z=L_z(y_j)-z^2,\qquad
 \Delta_\nu=P_{j,\nu}-P_{j,\sigma}.
\]

\begin{thm}
For fixed directions, (C) holds exactly when some $z$ in the cell satisfies
\[
 L_z(a),L_z(b),\eta_z>0,\qquad
 U_i(L_z)>0\ \text{on }[a,b]\quad(i\ne j).
 \tag{18}
\]
For (G), it suffices and is necessary to satisfy (18) or the following alternative for some $z$. Put
\[
 h=\max\big(\{0\}\cup\{-L_z(e):e\in\{a,b\},\ \sigma(e)=1\}\big).
\]
Require $h>0$, $\eta_z>h$ and $L_z(e)>h$ at every endpoint with $\sigma(e)=-1$. Also require, throughout $[a,b]$,
\begin{align*}
 U_i(L_z)+h(U_i(\sigma)-P_{i,\nu})&>0 &&(i\ne j,\ \text{all }\nu),\\
 (x-z)^2-h\Delta_\nu(x)&>0 &&(\max_{[a,b]}\Delta_\nu>0).
\end{align*}
The equivalence is existential in $z$.
\end{thm}

\begin{proof}
Normalize $r=1$ by scaling the compressed intercepts. Take $\kappa=0$ for (G) and $\kappa=1$ for (C). All outer and entrant residuals must exceed $\kappa$. On the winning cell the quadratic $U_j(T)-\beta_j H-P_{j,\sigma}$ has an interior minimum zero. It equals $c(x-z)^2$ with $c\ge0$. Matching coefficients gives
\[
 T=\sigma+cL_z,\qquad \beta_j=-1+c\eta_z.
\]
Thus $c>0$. Set $s=1/c$. Eliminating the other intercepts by choosing them just above $\kappa$ gives exactly
\begin{align*}
 L_z(e)+s(\sigma(e)-\kappa)&>0 &&(e=a,b),\\
 \eta_z&>(1+\kappa)s,\\
 U_i(L_z)+s(U_i(\sigma)-P_{i,\nu}-\kappa H)&>0 &&(i\ne j,\ \text{all }\nu),\\
 (x-z)^2&\ge s\Delta_\nu(x) &&(\text{all }\nu).
\end{align*}
The last two lines hold on the whole interval. Compactness supplies uniform slack for choosing the other intercepts. At each $x$ the largest $P_{i,\nu}$ is at least $H+U_i(\sigma)$, so decreasing $s$ relaxes the combined other-row tests. Positive parts of $\Delta_\nu$ are separated from $z$ because $\sigma$ is active in a neighborhood. Thus the last line always holds for sufficiently small positive $s$.

For (C) only upper restrictions on $s$ remain, which proves (18). For (G) the positive-sign endpoints require $s>h$. When $h>0$, test all upper restrictions at $h$ with strict inequalities. This is necessary by decreasing from a feasible $s>h$ and sufficient by compactness. In the last line, if $\Delta_\nu$ is positive somewhere, then $\Delta_\nu(z)<0$: a quadratic nonpositive near an interior zero cannot be positive elsewhere. Hence strictness at $h$ also holds at $z$.

If $h=0$ and a positive-sign endpoint has $L_z(e)=0$, the same $z$ need not satisfy (18). First decrease the feasible $s$ slightly while keeping it positive. The last inequalities then have strict slack away from a small neighborhood of $z$ wherever needed. Within that neighborhood $\Delta_\nu\le0$. Thus $z$ may be perturbed inside its cell, avoiding the finitely many zeros of $L_z(e)$ and of $L_z(a)-L_z(b)$. The other strict inequalities persist. The perturbed point satisfies either (18) or the positive-$h$ alternative. This also justifies using only open intervals in the one-variable search.
\end{proof}

\paragraph{Exact implementation.}
The script \texttt{fixed.py} enumerates sign pairs and, when necessary, the endpoint attaining $h$. All remaining positivity checks are quadratic in $x$. As in Section 8, isolate cuts in $z$ from the endpoint tests, leading coefficients, endpoint derivatives and discriminants. Joint rational isolation merges common roots. One rational sample per open interval suffices. The output records existence for each row and sign pair, combining disconnected cells of that same sign pair since their degree factors coincide. The script tests interior candidates only. Feasibility and the baseline degrees are separate parts of Theorem 8. For the positive test cases, \texttt{witness.py} reconstructs intercepts and checks the original four signed gap inequalities on the full interval using rational quadratic interpolation. It repeats this test after reversing the slope axis and checks that increasing the winning entrant intercept violates the normalized bound.

\section{Different maxima with and without the cap}
Take $a=-3$, $b=-1/20$, $y=-2$, $\delta=3$, one fixed block and $\rho=1$. The only sign pair is $++$, with regular denominator $P=2H-3x$. Since $L_z(z)=z(1+z^2)/3<0$ throughout the interval, (18) is impossible. Test (G) holds, for example at $z=-1/4$ with $c=3$ in the proof above. Theorem 8 gives maximum gap degree four and maximum capped degree two.

Both maxima occur in one rational example. Take the constant outer vector $(1,1)$, zero entrant vector, unit weight, outer intercept $43/20-33x/25$ and entrant intercept $4/3$. Then
\[
 T=43/20-33x/25-\sqrt2,\quad
 N=H(T(y)-4/3)-3xT,\qquad G/D=N/P.
\]
The cap is $T(b)=277/125-\sqrt2<0.99$. The derivative numerator $N'P-NP'$ increases on the interval and changes sign between $-0.11$ and $-0.09$. The quadratic $N-0.99P$ has positive leading coefficient and negative discriminant, and $N/P<1.01$ at $-0.1$. Thus strict support holds and the cap wins. Eliminating $\sqrt2$ from the discriminant in $x$ of $N-zP$ yields the irreducible quartic
\begin{align*}
 635040000z^4-8761132800z^3+39357395424z^2\\
 {}-64259593392z+33041121337 .
\end{align*}
The script \texttt{audit.py} verifies these assertions and checks the compression and tie identities used in Section 16.
\paragraph{Scope.}
The decision rule concerns maxima over the remaining rational data. It neither predicts the degree of every individual instance nor supplies an efficient implementation of general quantifier elimination.
\newpage
\section*{Computational material}
From the directory containing \texttt{main.tex}, run \texttt{python anc/run.py} with assertions enabled. The eleven scripts and reference logs are in \texttt{anc/}. Tested with Python 3.12.16, SymPy 1.14.0 and python-flint 0.9.0. The scripts verify the indicated examples and algebraic identities. The general existence and specialization arguments are mathematical proofs, not conclusions drawn from the finite tests.

\section*{References}
\begin{enumerate}
\item A. Sadahiro. Stability radii for two-point schedules with unrestricted row slopes. Hexagon submission 2612.13304, v1 (2026), Sections 1--5.
\item A. Sadahiro. Shared rows in two-point schedules: Compatibility and sharp arithmetic degrees. Hexagon submission 2612.13364, v1 (2026), Sections 1--3.
\item J.-P. Serre. Topics in Galois Theory. Second edition (2007), Proposition 3.3.5 and Theorem 3.5.3.
\item A. Sadahiro. Sharp algebraic degree of uniform stability radii for two-point schedules. Hexagon submission 2612.13236, v1 (2026), Sections 4, 6--7.
\item R. E. Wendell. The tolerance approach to sensitivity analysis in linear programming. Management Science 31 (1985), 564--578. doi:10.1287/mnsc.31.5.564.
\item H. Berthold, T. Heller and T. Seidel. A unified approach to inverse robust optimization problems. Mathematical Methods of Operations Research. doi:10.1007/s00186-023-00844-x.
\item J. Nie and K. Ranestad. Algebraic degree of polynomial optimization. SIAM Journal on Optimization. doi:10.1137/080716670.
\item J. Lindberg, L. Monin and K. Rose. The algebraic degree of sparse polynomial optimization. arXiv:2308.07765.
\item P. Rostalski and B. Sturmfels. Dualities in convex algebraic geometry. arXiv:1006.4894.
\item C. Bajaj. The algebraic degree of geometric optimization problems. Discrete \& Computational Geometry 3 (1988), 177--191.
\item J. Nie, P. A. Parrilo and B. Sturmfels. Semidefinite representation of the $k$-ellipse. arXiv:math/0702005.
\item G. Ottaviani and L. Sodomaco. The distance function from a real algebraic variety. arXiv:1807.10390.
\item The Stacks Project Authors. The Stacks Project, Tag 0AYQ, Degrees on curves, Lemmas 33.44.11 and 33.44.13.
\item S. Basu. Algorithms in real algebraic geometry: A survey. arXiv:1409.1534, Section 2.
\end{enumerate}
\end{document}